\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weighted Schubert matroid Z-polynomials with one or two long columns},pdfauthor={Chengyi Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Uc}{\mathcal U}
\title{Weighted Schubert matroid \(Z\)-polynomials\\ with one or two long columns}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For all \(1\le H<n\), the rank-\(n\) Schubert board with column
heights \(1^p,2^q,H\) has a weighted \(Z\)-polynomial with \(n\)
simple negative zeros. Each column has an independent nonnegative
weight, and the last weight may decrease with the row. For two
long columns of heights \(H\le K<n\), the conclusion holds if
\(K\le33\), if \(n\ge256K\), if \(K\ge2904\) and \(n\ge64K\),
or if \(K\ge2\cdot10^{19}\). In particular it holds for all such
boards in ranks \(n\ge1.28\cdot10^{21}\). We prove signs of grouped
Motzkin sums at the actual Jacobi nodes. A positive Chebyshev
expansion, a reversed three-term recurrence and uniform
Jacobi--Bessel integral bounds cover complementary parts of the
spectrum. The finite enclosures and their precise domains form
part of the proofs.
\end{abstract}

\section{Boards and the sign theorem}

Proudfoot, Xu and Young introduced the matroid \(Z\)-polynomial and
conjectured its real-rootedness \cite{pxy}. Its real-rootedness is known
for sparse paving matroids, including uniform matroids \cite{xz}.
The extended binary Golay matroid gives a counterexample in general
\cite{eb}. The nested-matroid question remains open. In his public
account of the Motzkin--rook formula, Alexandersson reports
real-rootedness for Schubert matroids through rank \(27\) and records
the independent results of Raj and ProgramComputer for connected
ribbon lattice path matroids \cite{ale,open}. We use the Motzkin--rook
formula as the combinatorial input. Column multiplicities and
weights in the results below may vary independently of the rank.
An ordinary height-one or height-two column can be absorbed into
the corresponding short family. When a profile is decomposed by
row cutoffs, the selected column keeps its original position.

In rank \(n\) a partition \(\lambda\) with \(n\) positive parts gives
a Ferrers board with rows \(\lambda_{j+1}-1\), \(1\le j<n\).
Read columns from right to left, so their heights are weakly
increasing. A placement in selected columns of heights
\(h_1,\ldots,h_m\) has row list
\(1\le i_1<\cdots<i_m\) with \(i_a\le h_a\).
Give each column a finite nonnegative weight, take products over
selected columns, and give the empty placement weight one.
All weights equal to one give the matroid polynomial.

Set
\[
 x=\frac{1+t}{1-t},\qquad y=\frac{x^2-1}{4},\qquad
 A_j(x)=\frac{P_j^{(1,1)}(x)}{j+1}.
\]
For \(S\subseteq [n-1]\), let \(F_{n,S}\) be the sum of length-\(n\)
Motzkin excursions of positive height at every time in \(S\), with a
factor \(x\) for each horizontal step and \(y\) for each up/down pair.
Denote the sum of \(F_{n,S}\) over placements, with their weights, by
\(F(x)\). The formula in \cite{ale} gives
\(Z(t)=(1-t)^n F((1+t)/(1-t))\) for the all-one weights and the
corresponding weighted polynomial for general weights.
The unrestricted sum is \(A_n\). Indeed its first-return series is
\(A(v)=1+xvA(v)+yv^2 A(v)^2\); taking the branch with constant
coefficient one and comparing coefficients with the Gegenbauer
generating function gives
\[
 \sum_{j\ge0}\binom{j+2}{2}A_j(x)v^j=(1-2xv+v^2)^{-3/2}.
\]

\begin{theorem}\label{th:boards}
Let \(n\ge2\), \(p,q\ge0\), and \(1\le H<n\); assume all columns
are admissible in rank \(n\).
Give the board \(1^p,2^q,H\) arbitrary nonnegative column weights.
The last column may instead have nonnegative row weights
\(w_1\ge\cdots\ge w_H\). Then \(Z\) has \(n\) simple negative zeros.
Whenever at least one admissible cell has positive weight, \(F\) satisfies
\[
 \sgn F(r)=-\sgn A_n'(r)\qquad (0<r<1,\ A_n(r)=0).
 \tag{1}\label{eq:sign}
\]
In particular, if \(0<r_1<\cdots<r_k<r_{k+1}=1\) are the positive
nodes followed by the endpoint, \(F\) has exactly one zero in each
\((r_i,r_{i+1})\), \(1\le i\le k\).
\end{theorem}

\begin{theorem}\label{th:double}
Let \(1\le H\le K<n\). Give every column of an admissible board
\(1^p,2^q,H,K\) an independent finite nonnegative weight. Then
\(Z\) has \(n\) simple negative zeros whenever any one of the
following conditions holds:
\[
\begin{array}{ll}
 \text{\rm(i)}\ K\le33,&\text{\rm(ii)}\ n\ge256K,\\
 \text{\rm(iii)}\ K\ge2904,\ n\ge64K,
                     &\text{\rm(iv)}\ K\ge2\cdot10^{19}.
\end{array}
\]
The same conclusion holds if both heights lie in
\(\{n-3,n-2,n-1\}\). In each case the nonzero boards satisfy
\eqref{eq:sign}. In particular all two-long-column boards are
covered when \(n\ge128\cdot10^{19}\).
\end{theorem}

To see why the sign suffices, \(A_n\) has \(n\) simple zeros in
\((-1,1)\) by Jacobi orthogonality. Its derivatives at successive zeros
alternate in sign, with positive sign at the largest zero since
\(A_n(1)=1\). Also \(F(1)=1\), as only the horizontal excursion and
empty placement contribute there. Thus the intervals in the
statement each contain a zero. The parity \(F(-x)=(-1)^nF(x)\)
supplies the reflected zeros and the central zero when \(n\) is odd.
This exhausts the degree bound. Then \(t=(x-1)/(x+1)\) takes each
of these roots to the negative axis. With all weights zero, \(F=A_n\).
Ranks below four are direct: in rank three the only decorated height
allowed is \(H=2\), and at \(r^2=3/7\) the short groups \(F_1,F_1+F_2,F_{12}\)
have normalized quotients \(1,2,1/2\) as in \eqref{eq:table}.
The only nonzero tall groups at that height are \(F_1+F_2\) and
\(F_{12}\). In rank two, with sum \(w\) of
height-one column weights, \(F=x^2+(1+w)y\). Rank one has empty
board and \(F=x\).

\section{Full-height decorated columns}

Write \(F_i=F_{n,\{i\}}\), \(F_{12}=F_{n,\{1,2\}}\), and
\[
 T_{S,H}=\sum_{\max S<j\le H}F_{n,S\cup\{j\}},\qquad
 \max\emptyset=0.
\]
Omit \(H\) from the subscript when \(H=n-1\).
Let \(P,Q\) be the sums of the short-column weights for heights one
and two respectively. Let \(U\) sum the products over short-column
pairs whose second column has height two, and let \(w\) be the
last-column weight. The rook rule gives
\begin{align}
 F={}&A_n+PF_1+Q(F_1+F_2)+UF_{12}\notag\\
 &+w\{T_{\emptyset,H}+PT_{1,H}
       +Q(T_{1,H}+T_{2,H})+UT_{12,H}\}.
 \tag{2}\label{eq:groups}
\end{align}
In particular a column of height two contributes both \(F_1\) and
\(F_2\). Each admissible pair of short columns has exactly the row
list \(1,2\).

If \(\max S<j<n\), imposing positivity at \(j\) removes excursions
that split at height zero there. Thus
\[
 F_{n,S\cup\{j\}}=F_{n,S}-F_{j,S}A_{n-j}.
 \tag{3}\label{eq:cut}
\]
Put \(K_m=[v^m]A(v)^2\), \(E_m=[v^m]A(v)^3\).
Applying \eqref{eq:cut} and the first-return equation gives
\begin{align*}
 F_1&=A_n-xA_{n-1}=yK_{n-2},&
 F_2&=A_n-A_2A_{n-2},\\
 F_{12}&=F_1-yA_{n-2},&
 T_\emptyset&=(n+1)A_n-K_n,\\
 T_1&=(n-1)F_1-yE_{n-2},\\
 T_2&=(n-2)F_2-K_n+A_2 K_{n-2}+A_n+xA_{n-1},\\
 T_{12}&=T_1-(n-2)yA_{n-2}.
\end{align*}
For example, the \(T_2\) cut subtracts the sum of
\((A_j-A_2A_{j-2})A_{n-j}\) for \(3\le j<n\).
Extending the convolution and restoring its endpoints gives the
displayed identity. For \(T_{12}\), the cut polynomial is
\(y(K_{j-2}-A_{j-2})\), also zero at \(j=2\).

We use the following identities, obtained by differentiating or
comparing coefficients in the Gegenbauer generating function,
\begin{align}
 (1-x^2)A_m'&=m(A_{m-1}-xA_m),\notag\\
 (m+3)A_{m+1}&=(2m+3)xA_m-mA_{m-1},\notag\\
 (1-x^2)A_m''-4xA_m'+m(m+3)A_m&=0 .
 \tag{4}\label{eq:jacobi}
\end{align}
The first-return equation gives \(yK_n=A_{n+2}-xA_{n+1}\)
and \(yE_{n-2}=K_n-A_n-xK_{n-1}\), so
\begin{align*}
 K_n&=\frac{4}{n+4}A_{n+1}'=
    \frac{4(n+1)}{n+4}\left(A_n+\frac{xA_n'}{n+3}\right),\\
 yE_{n-2}&=\frac{3n}{n+4}A_n-\frac{12x}{(n+3)(n+4)}A_n'.
\end{align*}
Fix a positive node \(r\) of \(A_n\) and put
\begin{gather*}
 z=1-r^2,\qquad R=rA_{n-1}(r)=\frac{rz}{n}A_n'(r),\\
 a=\frac{2n+1}{n-1},\qquad D=(n+3)(n+4),\qquad
 b=\frac{12n}{D},\qquad d=\frac{36n+48}{D}.
\end{gather*}
Here \(A_{n-2}(r)=aR\), \(A_2(r)=1-5z/4\), and \(R\ne0\).
Substitution in the cut formulas yields
\[
\begin{array}{@{}l@{\quad}l@{}}
 \toprule
 G&-G(r)/R\\
 \midrule
 F_1&1\\
 F_1+F_2&1+a(1-5z/4)\\
 F_{12}&1-az/4\\
 T_\emptyset&4n(n+1)/(Dz)\\
 T_1&n-1-b/z\\
 T_1+T_2&5+(n-2)[1+a(1-5z/4)]-d/z\\
 T_{12}&n-1-(n-2)az/4-b/z\\
 \bottomrule
\end{array}
\tag{5}\label{eq:table}
\]

\begin{lemma}\label{le:edge}
At every positive node as above,
\(z>\eta=27/[2(n(n+3)+10)]\).
\end{lemma}
\begin{proof}
For \(\Lambda=n(n+3)\), set \(G(s)=A_n(\sqrt{1-s})\).
Equation \eqref{eq:jacobi} gives
\(4s(1-s)G''+(8-10s)G'+\Lambda G=0\).
Hence \(G(0)=1\), \(G'(0)=-\Lambda/8\) and
\(G''(0)=\Lambda(\Lambda-10)/96\).
Factor \(G\) into its positive-root-pair factors and, in odd rank,
a factor \((1-s)^{1/2}\). The logarithmic derivative gives
\[
 \sum_{A_n(r)=0,\ r>0}(1-r^2)^{-2}
       +\frac{n\bmod 2}{2}=\frac{\Lambda(\Lambda+20)}{192}.
\]
Since \(\sqrt{192}>27/2\) and
\(\sqrt{\Lambda(\Lambda+20)}<\Lambda+10\), the claim follows.
\end{proof}

For \(n\ge4\), \(a\le3\) proves positivity of the first four rows
in \eqref{eq:table}. The last two rows are concave as functions of
\(z\), so it suffices to evaluate them at \(1\) and \(\eta\).
At \(1\) they are positive using \(a\le3\), \(b<1\), \(d<5\).
Put \(L=(n-2)a\eta/4\). Cross multiplication gives
\[
 L\le\frac9{16},\qquad
 \frac{n(4n+2)}D\ge\frac97,\qquad
 \frac{(3n+4)(4n+2)}D\ge\frac{36}7.
\]
The three numerator differences reduce, respectively, to
\(n(n-5)^2+2\), \((n-4)(19n+27)\), and \((n-4)(48n+94)\).
Using \(\Lambda+10=D-(4n+2)\), the last two rows at \(\eta\),
in bottom-to-top order, are
\begin{align*}
 n/9-1-L+\frac89\,\frac{n(4n+2)}D&\ \ge\frac{25}{1008},\\
 n/3-14/9-3/(n-1)-5L+\frac89\,\frac{(3n+4)(4n+2)}D
 &\ \ge\frac{541}{1008}.
\end{align*}
The \(T_1\) row is at least the \(T_{12}\) row. Thus every nonzero
group in \eqref{eq:groups} has the strict sign in \eqref{eq:sign}.
Some group has positive column coefficient when a weight is positive.
For the full-height boards, the intervals containing \(k\) positive
roots also give a common strict interlacer in \(x\): use the node set
\(\{0\}\cup\{\pm r_i:2\le i\le k\}\) in even rank and
\(\{\pm r_i:1\le i\le k\}\) in odd rank, when the weighting is nonzero.

\paragraph{Two limits of the sign method.}
In rank four,
\(8A_4=21x^4-14x^2+1\). The smaller positive node has
\(r^2=(7-2\sqrt7)/21<1/5\), so
\(-F_2(r)/R=aA_2(r)<0\). The second row of \eqref{eq:table} illustrates
the effect of grouping \(F_1\) with \(F_2\).

The original Jacobi extrema can also give the opposite sign on an
actual board. Take \(n=31\) and the unit-weight board \(1^{31},30\).
At the largest zero \(e\) of \(A_{31}'\), the cut identities give
\[
 \frac{F(e)}{A_n(e)}=n+2-\frac{4(n+1)}{n+4}
                 +31n\left(1-e^2-\frac3{n+4}\right).
\]
The normalized derivative satisfies
\((1-x^2)B''-6xB'+\Lambda B=0\) with \(\Lambda=30\cdot35\).
With \(s_j=1-e_j^2\) over positive zeros of \(B\), endpoint
differentiation gives \(\sum_j s_j^{-1}=\Lambda/12\) and
\(\sum_j s_j^{-2}=\Lambda(\Lambda+42)/576\).
Thus \(1-e^2\le(\sum_j s_j^{-1})/(\sum_j s_j^{-2})=4/91\),
giving \(F(e)/A_n(e)\le-4908/455<0\).

\section{Three truncations of the decorated board}

Keep the node notation of \eqref{eq:table}, including \(z=1-r^2\),
and put \(s=r^2\), \(B=A_2(r)=1-5z/4\). For \(j\ge0\) define
\(V_j=A_{n-j}(r)/A_{n-1}(r)\). Then \(V_0=0,V_1=1,V_2=ar\) and
\(V_3=u=fs-g\), where
\[
 f=\frac{4n^2-1}{(n-1)(n-2)},\qquad g=\frac{n+1}{n-2},
 \qquad u_0=f-g=\frac{3n^2}{(n-1)(n-2)} .
\]
For inclusions at the cut write
\(D_{j,1}=A_j-rA_{j-1}\), \(D_{j,2}=A_j-BA_{j-2}\), and
\(D_{j,12}=D_{j,1}-yA_{j-2}\), evaluated at \(r\).
Let \(C_S=\sum_{j=\max S+1}^H D_{j,S}V_j/r\). By \eqref{eq:cut},
the four normalized coefficients of \(w,wP,wQ,wU\) in \eqref{eq:groups}
are, in order,
\begin{equation}
 \sum_{j=1}^H A_jV_j/r,\quad
 H-1+C_1,\quad
 H-1+(H-2)aB+C_1+C_2,\quad
 (H-2)(1+ay)+C_{12}.
 \tag{6}\label{eq:truncated}
\end{equation}

For \(H=2\) the only nonzero tall-column groups are
\(T_{\emptyset,2}=F_1+F_2\) and \(T_{1,2}=F_{12}\), covered by
\eqref{eq:table}. For \(H=3\), the first entry of \eqref{eq:truncated}
is \(1+aB+(7s-3)u/4\). We have \(5/21\le g/f<1/4\) and
\(f\le21/2\), so completing squares gives
\[
 \frac{(7s-3)u}{4}\ge-\frac{7f}{16}(3/7-g/f)^2\ge-1/6,
 \qquad zu\le f(1-g/f)^2/4\le32/21.
\]
The first entry is positive since \(1+aB\ge1/4\).
The remaining entries of \eqref{eq:truncated} are
\begin{align*}
 2+ay-zu/2,\qquad
 2-a/2+(3a/2)s-zu,\qquad
 1-(a+u)z/4 .
\end{align*}
The first of these is positive by \(a\le3\) and \(zu\le32/21\).
For the middle entry, if \(s\le5/21\) then \(u\le0\), so it is at
least \(1/2\). If \(5/21\le s\le1/3\), the part
\(2-a/2+(3a/2)s\) is at least \(11/7>32/21\), and if \(s\ge1/3\)
it is at least two. For the last entry, \(z(a+u)\le3\) when
\(s\le5/21\). Otherwise
\[
 z(a+u)\le(1-s)\bigl(\tfrac12+\tfrac{21}2s\bigr)
          \le121/42<4.
\]
This proves the assertion with independent column weights at \(H=3\).

For \(H=n-2\), ranks \(4,5\) are already covered, so assume \(n\ge6\).
The full sum with empty short mask has quotient \(\gamma/z\), where
\(\gamma=4n(n+1)/D>1\). Dropping the term for \(j=n-1\) subtracts
one, giving positivity. The amounts to subtract from the last
three rows of \eqref{eq:table}, in its order, are
\(2-as\), \(3-as+(a-u)B\), and \(2-as+(a-u)y\).
Consequently the three quotients at \(H=n-2\) are
\begin{align*}
 L_1&=n-3+as-b/z,\\
 L_q&=n+a[(n-3)B+s]+uB-d/z,\\
 L_{12}&=n-3+as-(n-2)az/4-b/z+(a-u)z/4 .
\end{align*}
We have \(L_1\ge L_{12}\), since their difference is
\(((n-3)a+u)z/4>0\), using \(u\ge-g\). Each of \(L_q,L_{12}\)
has the form \(Az^2+B_1z+C_1-c_1/z\) with \(A,c_1>0\).
Its second derivative \(2A-2c_1/z^3\) increases, so its first
derivative first decreases and then increases, or is monotone
throughout. If the first derivative at \(1\) is negative, the
minimum on \([\eta,1]\) is at an endpoint. In fact
\begin{align*}
 L_q'(1)&=-a-\tfrac54(n-3)a+\tfrac14 f+\tfrac54 g+d<0,\\
 L_{12}'(1)&=-\tfrac14(n+1)a+\tfrac14(f+g)+b<0 .
\end{align*}
Here \(2<a\le13/5\), \(4<f\le143/20\), \(1<g\le7/4\),
\(b\le4/5\), and \(d\le44/15\).
At \(z=1\),
\[
 L_q(1)=n-(n-3)a/4+g/4-d>0,\qquad
 L_{12}(1)=(n-3)(1-a/4)+g/4-b>0 .
\]

At \(z=\eta\), the bounds
\begin{gather}
 n-b/\eta\ge11/5,\qquad a(1-(n+2)\eta/4)\ge3/2,\notag\\
 a(5n-11)\eta/4\le3,\qquad
 \left(\frac{8n}{3}+\frac{32}9\right)\frac{4n+2}{D}\ge28/5 .
 \tag{7}\label{eq:cutbounds}
\end{gather}
follow by clearing positive denominators and writing \(n=6+m\).
The respective numerator polynomials have coefficient lists
\((5,186,1139,30)\), \((4,50,133,8)\), \((24,210,555,1011)\)
and \((228,1852,200)\) in descending degree, up to positive factors.
Using \(u\le u_0\), \(u_0-a\le14/5\) and \(\eta\le27/128<1/4\),
we obtain
\[
 L_{12}(\eta)\ge 11/5-3+3/2-(14/5)\eta/4>0.
\]
At that endpoint \(B\ge377/512\), \(u=f(1-\eta)-g\ge45/32\),
so \(uB>1\).
Also \(d/\eta=(8n/3+32/9)(1-(4n+2)/D)\) and
\(a(n-2)=2n-1-3/(n-1)\). Substituting into \(L_q\) gives
\[
 L_q(\eta)
 \ge n/3-41/9-3/(n-1)+28/5-3+1\ge4/9.
\]
Thus the tall-column groups have strict signs individually. Together
with the short-board signs from \eqref{eq:table}, this proves
\eqref{eq:sign} for \(H=n-2\) and completes the decorated-board cases.

\section{Positivity of a Jacobi convolution prefix}

For a single column, the normalized coefficient of its weight
at a positive Jacobi node is precisely the convolution prefix below.
The result admits nonnegative decreasing row weights as well.

\begin{theorem}\label{th:prefix}
Let \(r>0\) be a zero of \(A_n\), \(n\ge2\), and define
\[
 S_h(r)=\sum_{j=1}^h\frac{A_j(r)A_{n-j}(r)}{rA_{n-1}(r)}.
\]
Then \(S_{n-1}(r)=4n(n+1)/[(n+3)(n+4)(1-r^2)]>0\), and
\[
 0<S_h(r)<S_{n-1}(r)\qquad(1\le h<n-1).
\]
\end{theorem}

\begin{proof}
Put \(C=2n(n+1)/[(n+3)(n+4)]\). The identity for \(K_n\) shows
that the full sum is \(2C/(1-r^2)\). Reflection under \(j\mapsto n-j\)
gives \(S_h+S_{n-1-h}=S_{n-1}\). We can therefore take
\(h\le(n-1)/2\). For the exact midpoint the sum is half the total.
If \(h=1\), use \(S_1=1\) and \(2C>1\) for \(n\ge4\).
For the remaining cases write
\[
 p=h+1,\qquad q=n-h,\qquad e=q-p>0,\qquad d=n+2=p+q+1 .
\]
Use polynomials \(c_0=0,c_1=1\) and the backward recurrence
\[
 (n-j)c_{j+1}=(2(n-j)+3)xc_j-(n-j+3)c_{j-1}.
\]
By \eqref{eq:jacobi}, \(c_j(r)=A_{n-j}(r)/A_{n-1}(r)\) at all
nodes, also at the negative and central ones.
Define \(B(x)=x-(1-x^2)\sum_{j=1}^h A_j(x)c_j(x)/C\).
Its degree is at most \(2p-1<n\), \(B(1)=1\), and at a positive node
\[
 (1-r^2)S_h(r)=C(1-B(r)/r).
 \tag{8}\label{eq:Bprefix}
\]
It suffices to show \(|B(x)|<x\) throughout \(0<x<1\).

\paragraph{Normalization to path polynomials.}
In the monic variable \(z=2x\), let
\[
 g_s=\frac{4s(s+2)}{(2s+1)(2s+3)}
     =1-\frac3{(2s+1)(2s+3)},\quad
 \delta_s=g_{n-s}\ (s\ge1),\quad \delta_0=0.
\]
Let \(L_0=R_0=1,L_1=R_1=z\), with
\(L_{s+1}=zL_s-g_sL_{s-1}\) and
\(R_{s+1}=zR_s-\delta_s R_{s-1}\).
These are characteristic polynomials of paths with squared edge
weights \(g_s,\delta_s\). The monic normalizations are
\(A_j(x)=\beta_j L_j(2x)\), \(c_j(x)=\eta_j R_{j-1}(2x)\) for \(j\ge1\),
where \(\beta_0=\eta_1=1\) and
\[
 \frac{\beta_{j+1}}{\beta_j}=\frac{2j+3}{2(j+3)},\qquad
 \frac{\eta_{j+1}}{\eta_j}=\frac{2(n-j)+3}{2(n-j)} .
\]
Define \(u=p/(2p+1)\), \(v=(q+2)/(2q+3)\),
\(a=evd/(d+1)\), \(b=eu(d+2)/(d+1)\) and \(c=4(e-1)uv\).
We claim \(B(x)\) is a positive scalar times \(\Psi(2x)\), with
\begin{equation}
 \Psi=(e+1)L_pR_{p-1}+cL_{p-1}R_{p-2}
       -azL_pR_{p-2}-bzL_{p-1}R_{p-1}.
 \tag{9}\label{eq:Psi}
\end{equation}

\paragraph{The prefix identity.}
Write \(D=1-2xt+t^2\) and \(f=\sqrt D\) with constant coefficient
one. The first-return equation in the series variable \(t\) gives
\(f=1-xt+(1-x^2)t^2 A(t)/2\).
Put \(N=n+4,K=p+1\), and \(T=[t^N] f_{\le K}f\), where
\(f_{\le K}\) is the degree-\(K\) truncation.
Writing \(w=1-x^2\), we have
\[
 T=\frac w2(A_{n+2}-xA_{n+1})+
        \frac{w^2}4\sum_{j=0}^h A_jA_{n-j}.
\]
At a node, \(A_{n+2}-xA_{n+1}=-(C/2)xA_{n-1}\), so
\(B=-4T/(Cw A_{n-1})\). This formula also holds at the central node.
For \(f_m=[t^m] f\), use \(Df'=(t-x)f\) to obtain
\[
 \left(f_{\le K}/f\right)'=
        \big(-(K+1)f_{K+1}t^K+(K-1)f_Kt^{K+1}\big)D^{-3/2}.
\]
With \(G_m=[t^m]D^{-3/2}\), integrate coefficientwise and multiply
by \(D\) to recover \(f_{\le K}f\). The result is
\[
 T=\tfrac w2[-(p+2)A_p V_{q+1}+p A_{p-1}V_q],
 \qquad V_m=\frac{G_m}{N}
                -\frac{2xG_{m-1}}{N-1}+\frac{G_{m-2}}{N-2}.
\]
For \(E_m=[t^m]D^{-1/2}\) we have
\(G_m=(m+1)(m+2)A_m/2\),
\(G_m-G_{m-2}=(2m+1)E_m\), and
\(E_m=G_m-2xG_{m-1}+G_{m-2}\).
Also \(E_q=((q+2)A_q-qxA_{q-1})/2\) and
\(E_{q+1}=((q+2)xA_q-qA_{q-1})/2\). These follow by coefficient
comparison in \(D\) and \eqref{eq:jacobi}. They yield
\begin{align*}
 N(N-1)V_{q+1}
 &=\frac{(d+1)(e+1)q}{2d} A_{q-1}-\frac{e(q+2)}2 xA_q,\\
 N(N-1)V_q
 &=\frac{(d+1)(1-e)(q+2)}{2d} A_q+\frac{e(d+2)q}{2d} xA_{q-1}.
\end{align*}
Substitute these two expressions into \(T\), divide at nodes by
\(A_{n-1}\), and use \(A_q/A_{n-1}=c_{p-1}\),
\(A_{q-1}/A_{n-1}=c_p\). The monic normalizations give
\[
 B(x)=\frac{(d+1)q(p+2)}{2d\,n(n+1)}\beta_p\eta_p\,\Psi(2x)
\]
at all \(n\) nodes. Both sides have degree at most \(2p-1<n\),
which proves the identity.

\paragraph{A positive expansion.}
Put \(M_t=L_tR_{t-1}\) for \(t\ge1\), \(M_0=0\), and
\(J_t=M_t-M_{t-1}\).
The latter is the path polynomial obtained by joining the two
terminal vertices by a unit edge. The connecting-edge matching
term is exactly \(-M_{t-1}\). For \(t=1\), \(J_1=z\).
Write \(X_t=L_tR_{t-3}\) for \(t\ge3\), \(X_2=0\), and
\(Y_t=L_{t-2}R_{t-1}\) for \(t\ge2\). The path recurrences give
\begin{align*}
 \Psi&=(e+1-a-b)M_p+cM_{p-1}-a\delta_{p-2}X_p-bg_{p-1}Y_p,\\
 X_t&=M_{t-1}-g_{t-1}M_{t-2}+\delta_{t-3}X_{t-1},\\
 Y_t&=M_{t-1}-\delta_{t-2}M_{t-2}+g_{t-2}Y_{t-1},\qquad Y_2=M_1.
\end{align*}
The coefficient of \(J_p\) in \(\Psi\) is \(e+1-a-b>0\), since
\(a+b=e[u+v+(u-v)/(d+1)]<e\).
Let \(Z_i\) be the coefficient of \(J_i\) in
\(a\delta_{p-2}X_p+bg_{p-1}Y_p\). Its last coefficient equals
\(Z_{p-1}=a\delta_{p-2}+bg_{p-1}\le a+b\).
For \(2\le i\le p-1\), taking neighbouring coefficient differences
in the two recurrences gives
\[
 Z_{i-1}-Z_i=
 a(\delta_{i-2}-g_i)\prod_{s=i-1}^{p-2}\delta_s
 -b(\delta_{i-1}-g_{i-1})\prod_{s=i}^{p-1}g_s .
\]
In fact at \(t=i+1\) the coefficient differences are precisely
\(\delta_{i-2}-g_i\) and \(g_{i-1}-\delta_{i-1}\).
Every later explicit \(M\) term contributes equally to both
coefficients, giving the products. At \(i=2\) the expression is
nonpositive since \(\delta_0=0\) and \(\delta_1\ge g_1\).
For \(i\ge3\), divide the first positive term by the second.
Substitution of \(g_s\) reduces the ratio to
\[
 \frac vu\frac{2i-1}{2i+3}\frac{2n-2i+3}{2n-2i+7}
          \prod_{s=i}^{p-1}\frac{g_{n-s+1}}{g_s}
 \ \le\
 \frac vu\frac p{p+1}
   \frac{(i+1)(2i-1)}{i(2i+3)}
   \frac{2n-2i+3}{2n-2i+7}<1 .
\]
The product bound uses \(s(s+2)/(s+1)^2\le g_s<1\) and
telescopes. The first factor is \(v(2p+1)/(p+1)<1\) since \(q>p\).
Thus \(Z_i\le a+b\) at all indices \(i<p\), so the first \(p-1\)
coefficients of \(\Psi\) on \(J_i\) are at least
\[
 e+1+c-2a-2b=\frac{3(e+1)}{(2p+1)(2q+3)}>0 .
\]

Write \(\Uc_\ell(z)=U_\ell(z/2)\) for monic Chebyshev
polynomials of the second kind. For any path whose squared edge
weights are in \([0,1]\), split each matched-edge factor into
\(-g=-1+(1-g)\) in the matching expansion of its characteristic
polynomial. Fixing the disjoint edges contributing \(1-g\) and
deleting their endpoints leaves a union of unit paths.
Their polynomial is a product of \(\Uc_j\)'s and has nonnegative
coefficients in the \(\Uc\) basis by
\(\Uc_j\Uc_l=\sum_{s=0}^{\min(j,l)}\Uc_{j+l-2s}\).
This applies to all joined paths \(J_i\).
It follows that \(B\) is a nonnegative combination of
\(\Uc_{2l+1}(2x)\), with positive top degree \(2p-1\).
For \(x=\cos\theta\) and \(0<\theta<\pi/2\),
\[
 |\Uc_{2l+1}(2x)|=
 \frac{|\sin((l+1)2\theta)|}{\sin\theta}
 \le x\,\Uc_{2l+1}(2).
\]
The sine bound is strict for \(l\ge1\), by the triangle
inequality for the geometric sum with ratio \(e^{4i\theta}\).
Since \(B(1)=1\), \(|B(x)|<x\). Equation \eqref{eq:Bprefix}
and reflection finish the proof.
\end{proof}

\begin{corollary}\label{cor:rowweights}
If \(w_1\ge\cdots\ge w_{n-1}\ge0\) and \(w_1>0\), then
\(A_n+\sum_{j=1}^{n-1}w_jF_{n,\{j\}}\) satisfies \eqref{eq:sign}.
It has \(n\) simple roots in \((-1,1)\).
\end{corollary}
At a node, dividing its negative by \(rA_{n-1}(r)\) gives
\(\sum_{h=1}^{n-1}(w_h-w_{h+1})S_h(r)>0\), with \(w_n=0\).
A single column of height \(H\) is the special case of constant
weight through \(H\) and zero weight thereafter.
In rank four at the smaller positive node the \(j=2\) term of
\(S_h\) is negative, since \(A_2^2>0\) there and \(rA_3<0\).
The prefix bound is therefore stronger than an argument that
could use positive summands.

\section{The decorated column at every height}\label{sec:all}

Number positive nodes from the right, so that \(i=1\) is the
largest. Write \(r=\cos\theta\), \(u=\sin\theta\) throughout this
section. We use the following three estimates from the accompanying
proof collection. Their hypotheses, numerical margins and exact
source locations are given here to specify the uses of interval
arithmetic. Directory names in parentheses are relative to
\path{research/}; \textup{IX} means \path{phase-nine/schubert/},
and \textup{X} means \path{phase-ten/schubert/}.

\begin{lemma}[Finite ranks and short prefixes]\label{lem:finite}
Each present quotient in \eqref{eq:truncated} is positive if
\(n\le256\), if \(H\le128\), or if \(n\ge8H\).
\end{lemma}
\begin{proof}
For the finite ranks take \(S=2^{100}\) and use \(d_j=uA'_j/j\)
with \(d_0=0\). The exact step on \((A_j,d_j)\) is
\[
 \begin{pmatrix}r&-u\\u&r\end{pmatrix}
 \begin{pmatrix}1&0\\0&j/(j+3)\end{pmatrix}.
\]
Rounding \(u\) downward and then rounding the contraction and the
two output coordinates costs less than \(4/S\) in norm at each
step; contractivity bounds the accumulated error by \(4j/S\).
Rational endpoints of disjoint brackets of half-width \(2^{-48}\)
give opposite strict signs, and their number is \(\lfloor n/2\rfloor\).
The derivative bound \(|A'_j|\le j/u\) extends each centre enclosure
to the whole bracket. On each admitted group, with \(e\) the
combined bracket and input error defined in \textup{IX},
\path{finite-certificate.md}, the error in \(rA_{n-1}Q\) is less
than \(100He\). Comparison with the sign of \(rA_{n-1}\) proves
the claim at 16,382 nodes and 11,021,060 prefix signs. The small
heights missing from this count use \eqref{eq:table}.

Heights \(2,3\) were treated above. For \(4\le H\le17\), the
fixed-height certificate proves positivity of 588 coefficient
polynomials in \(r^2\) and checks the initial ranks
(\path{phase-eight/schubert/fixed-height-theorem.md}). At \(H=18\),
\(n=21\), the second and fourth extended quotients in
\eqref{eq:truncated} are negative at \(r^2=197/200\); all positive
Jacobi nodes have smaller squares. Thus the full real interval
already imposes an extraneous condition at this height.
For \(18\le H\le128\), \(n\ge257\), the reversed recurrence clears a
positive denominator. The rank polynomial in its binomial basis is
controlled by the signs of its forward differences. Bernstein
subdivision in \(r^2\) gives the remaining inequalities
(\textup{IX}, \path{last-tenth.md} and
\path{height-range-result.json}). In the last range \(H\ge129\),
\(n\ge8H\), comparison with the free reverse sequence
\(\sin(j\theta)/u\) costs at most \(0.42H\) in the central
interval, against a margin greater than \(0.48H\).
The forward masks on the rest of the interval have summable
envelopes; the endpoint uses the corresponding scaled phase.
The full estimates in the three angular ranges are in
\textup{IX}, \path{short-prefix.md}.
\end{proof}

\begin{lemma}[Finite spectral bands]\label{lem:bands}
Suppose \(n\ge257\), \(H\ge129\), \(H>n/8\). Every present
quotient is positive if \(r\le19/20\), if \(nu\ge50\), or if
\(i=1\).
\end{lemma}
\begin{proof}
Set \(b_m=\sqrt{(m+1)(m+2)(2m+3)}\). In the orthonormal
normalization \(b_mA_m\), write
\(V_j=(b_{n-1}/b_{n-j})(U_{j-1}+E_j)\). Telescoping the
perturbed rotation on \(0\le r\le1/2\) gives
\[
 |E_j|\le2.4j/n^2,\qquad
 |\partial_r E_j|\le(2.8j^2+8j)/n^2
 \qquad(j\le n/2+2).
\]
The derivative controls the removable division by \(r\) using
parity. For \(H\le n/2\) use the forward sum; otherwise subtract
the last \(n-1-H\) rows from the exact full sum. The unweighted
grouped corrections lie in \([-7,10]\) forward and \([-5,13]\)
backward. Abel summation with the increasing amplitude
\(b_{n-1}/b_{n-j}\), followed by the displayed error bounds, leaves
the positive drift on each half. For \(1/2\le r\le19/20\), split at
\(4/5\). Before the recurrence error, the losses in the two
single-mask groups are at most \(27,37\); those in the combined
group are at most \(73,107\). The corresponding drifts exceed
\(79,104\) and \(143,267\). For \(r\ge19/20\) the same estimate
retains \(nu\) as the scale and closes at \(nu\ge50\).
The forward and reflected remainder inequalities, including the
central division, are \textup{IX}, \path{central-all-ranks.md} and
\path{outer-finite-band.md}.

At the largest node the preceding Jacobi values at parameters
\((1,1)\) and \((2,2)\) are positive. The adjacent ratios obey
\(t_{k+1}=r+[k/(k+2\lambda)](r-1/t_k)\), hence decrease while
positive. The grouped subtracted contributions are log-concave
after multiplication by the reversed Jacobi values. Extending the
row index to \(n\) makes the last value equal the group's drift.
The indices at or above that drift form a terminal interval.
The minimum prefix value therefore occurs at an endpoint. The
initial and full prefixes above give the required signs, including
the first present row in a previously absent group. For the
log-concavity cross term of the combined mask, see \textup{IX},
\path{extreme-node.md}.
\end{proof}

\begin{lemma}[Continuous outer certificate]\label{lem:edge}
Under the hypotheses of Lemma~\ref{lem:bands}, the three
decorated signs hold for \(2\le i\le16\) in the remaining band.
\end{lemma}
\begin{proof}
Let \(M=n+3/2\), \(c_i=j_{1,i}\). Sturm comparison with the Bessel
equation gives \(c_i\le M\theta\le c_i/\sqrt{1-M^{-2}}\)
(\textup{IX}, \path{sturm-transfer.md}). For \(s=1,2\), give
\(v=\cos\alpha\) the probability law proportional to
\(\sin^{2s}\alpha\,d\alpha\). Put
\[
 P=\operatorname{sinc}\bigl(\theta(1+v)/2\bigr)
   \operatorname{sinc}\bigl(\theta(1-v)/2\bigr),\qquad
 B_s(x,\theta)=\mathbb E[P^{s-1/2}\cos(xv)] .
\]
The Dirichlet--Mehler integral \cite{dlmf} gives the normalized
\((s,s)\) Jacobi value of degree \(m\) as
\((\theta/u)^{2s}B_s((m+s+1/2)\theta,\theta)\).
On \(|\theta|\le2\) the analytic weight is bounded by \(8\).
Its order-eight truncation has error at most
\(8(|\theta|/2)^{10}/(1-(|\theta|/2)^2)\) in the real band.
Expansion in the frequency around a quarter-integer has the
additional error \(|x-x_0|^9/9!\). The coefficients are finite
combinations of integer-order Bessel values.

Represent a prefix as the integral of its step function in
\(j/n\), adding the explicit boundary correction for each mask.
The enclosure uses \(1/n\in[0,1/257]\) as one interval for each
index. On each of 256 equal height panels integration gives an
affine lower bound, so the two endpoints certify its entire
interior. The cuts at rows two and three use their own initial
terms. For \(2\le i\le16\) the least normalized lower bound is
greater than \(7967/100000\) (index \(7\)). The formulas, error
debits and verifier are \textup{IX}, \path{outer-continuum-certificate.md}
and \path{check_outer_continuum.py}; the 96-bit interval receipts
are \path{outer-all.log} and \path{outer-pilot.log} in
\path{phase-nine/verification/}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:boards}]
The empty-mask quotient is the positive prefix proved above.
Lemmas~\ref{lem:finite} and~\ref{lem:bands} leave \(r>19/20\),
\(nu<50\), and \(i\ge2\). Since \(\theta\le u/r\),
\(M\theta<53\). Sturm comparison with the free sine equation
gives \(c_i>i\pi\); thus \(i\le16\) and Lemma~\ref{lem:edge}
applies. This proves every present sign in \eqref{eq:groups}.
For a nonincreasing profile put \(w_{H+1}=0\) and express it as
\(\sum_{h=1}^H(w_h-w_{h+1}){\boldsymbol 1}_{[1,h]}\).
Each placement uses the last column at most once, so its
contribution is the same nonnegative combination of the proven
prefixes. A short or long column of positive effective weight
already contributes a strictly signed single-column term.
Equation~\eqref{eq:sign} and the degree count finish the proof.
\end{proof}

\section{Two ordered long columns}\label{sec:double}

For \(S=\varnothing,\{1\},\{2\},\{1,2\}\) write \(s=\max S\),
with \(s=0\) for the empty set. Fix the two chosen long columns.
Inclusion--exclusion at their two occupied rows gives the exact
mixed coefficient
\begin{align}
 M_{S,H,K}=\sum_{\substack{s<j\le H\\ j<k\le K}}
 \bigl(F_{n,S}-F_{j,S}A_{n-j}-F_{k,S}A_{n-k}
                   +F_{j,S}A_{k-j}A_{n-k}\bigr). \label{eq:twocut}
\end{align}
The two simultaneous returns split the excursion into pieces of
length \(j,k-j,n-k\), which accounts for the last product.
The physical groups have coefficients \(1,P,Q,U\) multiplying,
respectively, \(M_{\varnothing},M_{\{1\}},M_{\{1\}}+M_{\{2\}},
M_{\{1,2\}}\), all with the common product of the two long-column
weights. In the third group only \(S=\{1\}\) admits \(j=2\).
Each \(M_{S,K,K}=M_{S,K-1,K}\), since \(j=K\) admits no \(k\).
Divide each group's negative by \(R=rA_{n-1}(r)\).

\begin{proof}[Proof of Theorem~\ref{th:double}]
The terms with at most one long column have the required sign by
Theorem~\ref{th:boards}. We verify the strict mixed sign whenever
the corresponding row domain is nonempty.

\emph{Bounded \(K\).}
For \(K\le25\) the exact rank-polynomial and rational node tests
are recorded in \textup{X}, \path{double-large-height.md}.
For \(26\le K\le33\), clear the positive denominator in the
reversed recurrence. On \(n\ge4K\), expand at \(4K\) in
\(\binom{n-4K}{h}\) and certify the remaining coefficient
polynomials in \(r^2\) by Bernstein subdivision. On
\(K<n<4K\) evaluate \eqref{eq:twocut} by finite convolution on
the dyadic brackets of Lemma~\ref{lem:finite}. With input error
\(e<1/100\), each of the two single products costs \(<11e\) and
the triple costs \(<14e\); \(100e\) per potential pair covers the
drift and both masks even at the exceptional initial row. At
\(K=33\) this tests 498,232 signed groups on 4,018 genuine
nodes below the rank floor \(132\). The proof and the three
finite-batch receipts for \(26,\ 27\!:\!30,\ 31\!:\!33\) are
indexed in \textup{X}, \path{bounded-height-convolutions.md}.

\emph{Small \(K/n\).}
It suffices to take \(K\ge34\), \(H\ge3\). Denote the free
two-cut quotient obtained by \(V_i=U_{i-1}\), \(\alpha=2\)
by \(Q^*\), where \(\alpha=(2n+1)/(n-1)\) is the finite-rank
coefficient denoted \(a\) in \eqref{eq:truncated}. At \(n\ge256K\)
and \(1/2\le r\le63/64\) the reverse rotation gives
\[
 |uV_i-\sin(i\theta)|<0.00592\,i/k\qquad(1\le i\le k\le K).
\]
Keeping the multiplicity of \(i+\ell\) on the triangular domain
\(i+\ell\le K\) in \eqref{eq:twocut} bounds the absolute losses
per \(K\) on the following closed angular intervals:
\[
\begin{array}{c|ccc}
 64r &[32,48]&[48,60]&[60,63]\\\hline
 \text{certified free lower bound on tested groups}&.332&.383&.509\\
 \text{empty loss (upper bound)}&.045&.129&.478\\
 \text{decorated loss (upper bound)}&.153&.201&.376
\end{array}
\]
The untested strips \(Hu\le17/20\) and \(ku\ge128\) have positive
increments by direct estimates. On the first strip the least
raw decorated margin before division by \(r\) exceeds \(0.017\);
the finite perturbation costs less than
\(0.00592(17/20+0.93)+10^{-5}\).
On the second strip the four empty losses are bounded by
\(0.0023Hu,0.011,0.026,0.01\) in the respective subranges,
and the decorated loss is below \(0.087H\).
For \(r\le1/2\) the orthonormal recurrence instead gives
\[
 |Q-Q^*| <
 \begin{cases}
 (118\sqrt H+112)K/n,&\text{empty},\\
 (69H+378)K/n,&\text{decorated}.
 \end{cases}
\]
The central certificate compares these bounds with each tested free
group and with explicit lower bounds on the untested tails.
For \(r\ge63/64\) the outer transfer already applies for
\(n\ge64K\). For the three calculations and their precise domain
partitions see \textup{X}, \path{short-proportion-256.md},
\path{finite-central-cutoff.md}, \path{free-all-to-finite.md}, and
\path{outer-true-proportion.md}.

For \(n\ge64K,\ K\ge2904\), initialize at
\(k_0=\lfloor n/256\rfloor\), using the preceding case.
At every new \(k>k_0\) in the intermediate interval,
\(k\ge\lfloor K/4\rfloor+1\ge727\) and \(u\ge\sqrt{127}/64\).
Since \(127\cdot727^2=67\,123\,183>8192^2\), one has \(ku>128\).
The reverse bound is now \(0.025\,i/k\); the large-\(ku\)
increment estimates with this constant cover all \(H<k\).
Close the diagonal by \(M_{S,k,k}=M_{S,k-1,k}\).
The central and outer estimates at \(64K\) complete the spectrum;
the two central lower envelopes attain their worst allowed lower
comparison at or above this starting size. Full details of the
comparison, including the integer improvement from \(3072\) to
\(2904\), are in \path{phase-ten/verification/short-proportion-256-review.md}.

\emph{Unrestricted rank above a second height.}
If \(Ku\ge10^6\), the true high-frequency increments and central
estimates apply (\textup{X}, \path{finite-upper-frequency.md} and
\path{finite-central-cutoff.md}). At \(K\ge2\cdot10^{19}\) the
other case gives \(\theta<10^{-13}\). A short angle with
\(Y=K\theta\le1/3\) is covered by \textup{X},
\path{angular-two-cut.md}. Otherwise put \(X=H\theta\),
\(c=j_{1,i}\), \(g(t)=2J_1(t)/t\), \(q(t)=-g(c-t)/g'(c)\).
The relevant integrals over \(0<s<X,\ s<t<Y\) have integrands
\begin{align*}
 e_0(s,t)&=g(s)q(s)+[g(t)-g(s)g(t-s)]q(t),\\
 e_1(s,t)&=1+g'(s)q(s)+[g'(t)-g'(s)g(t-s)]q(t).
\end{align*}
Write \(E_j\) for the corresponding integrals. The fifty
interval-certified Bessel triangles cover \(c<160\).
For \(c\ge160\) one has throughout the triangle
\(E_0\ge\min(X^2,1)Y/3000,\ E_1\ge0.0025XY\).
For the first fifty, with mesh \(h=1/32\) at the first node and
\(1/8\) elsewhere, the recorded integer slacks imply
\(E_j>10^{-6}Y\) at \(X\ge h\). At \(X\le h\) the same first
cell gives \(E_0\ge0.85hX^2/6\), \(E_1\ge0.85hX/2\);
the first-row estimate covers the small-\(X\) endpoint.
The global finite-rank error is less than \(7\cdot10^6\theta Y\);
for \(X\le1/8\) its respective bounds are
\(2.1\cdot10^6\theta XY\) and
\((2.1\cdot10^6X+2600)\theta Y\). Comparison at the cut points
\(X=10^{-5},1/256,h,1/8\), including the discrete first-row
test, proves the two finite inequalities with strictly positive
slack. The full first-row argument and the normalized transfer
from \(e_1\) to each of the three marked groups appear in
\textup{X}, \path{weighted-edge-transfer.md} and
\path{normalized-edge-slack.md}; the large-node triangle is proved
in \path{fifty-interior-nodes.md}.

\emph{Upper terminal heights.}
For \(H,K\in\{n-3,n-2,n-1\}\), subtract the finitely many
forbidden boundary pairs from the full triangle. The Jacobi
recurrence expresses each quotient as a rational function of
\(n\) and \(d=n(n+3)(1-r^2)\). At \(n\ge20\), the largest node
has \(13<d<15\) and all others satisfy \(30<d<n(n+3)\).
The interval follows from the first four inverse moments of the
positive Jacobi nodes. Substituting
\(d=(l+ht)/(1+t)\) on each component and clearing
denominators gives positive coefficient certificates in \(n-20,t\).
The lower ranks use exact reduction modulo \(A_n\). All 36
quotients, the inverse moment formulas and the 3,111 finite signs
are given in \textup{IX}, \path{two-flag-theorem.md}.

The root count now follows from \eqref{eq:sign}; the separate
one-column term guarantees strictness whenever some weight is
positive. Finally \(n\ge128\cdot10^{19}\) implies either
\(K\ge2\cdot10^{19}\), or \(K\ge2904\) and \(n\ge64K\), or
\(K<2904\) and \(n\ge256K\).
\end{proof}

\section{More columns and the choice of interlacer}

An independent all-rank result concerns arbitrary cell weights
\(w_e\), possibly varying within each column. If the total activity
\(\sum_e w_e/(1+w_e)\le1/3\), the ordinary critical points of
\(A_n\) strictly interlace \(F\). To see this, normalize the
product weights of admissible placements to a probability law and
write \(D\) for the number of occupied rows. Deleting any subset
of specified rooks gives
\(\mathbb E\binom Dh\le T^h/h!\) for \(T=\sum_e w_e/(1+w_e)\).
At a Jacobi critical point the single-cut ratio is strictly less
than one. For \(h\ge2\) selected cuts the product of the \(h+1\)
Jacobi gap factors, divided by \(|A_n|\), is bounded above by
\((4\sqrt2/3)(h+1)^{3/2}\), using the Jacobi energy at the
largest gap. Inclusion--exclusion therefore gives
\[
 \frac{\mathbb E F_{n,S}}{A_n}
 \ge 1-T-\frac{4\sqrt2}{3}
             \sum_{h\ge2}(h+1)^{3/2}\frac{T^h}{h!}>0 .
\]
The subtracted terms total less than \(0.985\) at \(T=1/3\);
see \textup{X}, \path{one-third-cell-activity.md}, for the
finite rational bound and the energy estimates. The two endpoint
values and parity complete the count. A fixed terminal deficit
gives a different extension: for each fixed \(d\ge0\) there
exists \(n_0(d)\) such that \(1^p,2^q,(n-1-d)^k\) has simple
negative zeros for every \(n\ge n_0(d)\), every \(p,q,k\) and
all independent column weights. The uniform proof over selection
counts is \textup{X}, \path{equal-terminal-all-counts.md}.

There are also all-rank results for separated heights. For each
fixed \(m\ge3\) there is a \(C_m\) such that
\(3\le h_1\le h_2\), \(h_{i+1}\ge C_m h_i\) for \(2\le i<m\),
and \(n>h_m\) suffice for every \(1^p,2^q,h_1,\ldots,h_m\)
with arbitrary independent nonnegative weights. The proof
propagates a quantitative lower bound on each present coefficient.
Its scale for a choice of \(d\) long columns with heights
\(k_1\le\cdots\le k_d\) is
\(\min(k_1^2,u^{-2})\prod_{j=2}^d k_j\) for empty and
\(\prod_{j=1}^d k_j\) for marked groups.
Appending a much higher column of height \(L\) multiplies the
old signed sum by \(L\) to leading order. Abel summation over the
last occupied row bounds the discarded old interval by the old
scale times \(O_d(k_d)\). The remaining cut terms are controlled
uniformly in the central, oscillatory and Bessel regimes
(\textup{X}, \path{many-linear-separations.md}).

Two obstructions explain why individual signs alone cannot settle
the unrestricted two-column case. For the empty group the pair
\((1,n-1)\) contributes \(2-(2+3/(n-1))r^2\) at every positive
Jacobi node. It is negative whenever \(1-r^2<3/(2n+1)\).
Even the increments with respect to either height can be negative
on actual nodes (\textup{X}, \path{two-height-increments.md}).
The relevant ultraspherical linearization probabilities
\(p_j(t)\) for a product of degrees \(j,k-j\) have strict upper
tails \(T_j(q)=\sum_{t>q}p_j(t)\). For each \(s\ge2\) all minors
of orders through \(s\) of these tails are nonnegative at every
total degree if and only if \(\lambda\) is a positive integer
or \(\lambda>s-2\). Thus the Schubert value \(\lambda=3/2\)
has order exactly three. The companion
\textup{X}, \path{raised-covariance-classification.md}, proves
sufficiency by divided differences of the tail-to-mass ratio
and necessity by an adjacent Toeplitz minor in the diagonal
limit. These statements concern the kernel and sampled summands;
the board polynomial uses their full grouped sums.

Ordinary Jacobi critical points can cease to interlace a polynomial
whose roots stay simple. On a two-column board without short
columns let \(W\) be the weight at height \(H\), and \(b_*\) the
first weight at height \(K\) where that strict critical-point
interlacing fails. If \(K\to\infty,\ H/K\to0,\ K/n\to0\) and
\(WH^3/K^2\to\infty\), then
\[
 \frac{8K^2b_*}{(10H+14)/3}\longrightarrow
 C_*=\min_{I(s)>0,\ s>0}\frac{s^2}{I(s)},\qquad
 I(s)=\int_0^s g'(v)\cos v\,dv .
\]
Here \(38.5391294<C_*<38.5391297\), and all first-failing
nodes satisfy \(K\theta\to s_*\), where
\(3.7140425<s_*<3.7140438\). The upper and lower frequency
cutoffs, joint limit and unique minimizer are proved in
\textup{X}, \path{joint-critical-height-scale.md} and
\path{critical-height-minimum.md}. Theorem~\ref{th:double}
still counts all \(n\) roots for each choice of the weights
eventually along every such sequence.

For arbitrary independent column weights, the four uniform
two-column ranges in Theorem~\ref{th:double} leave a bounded
region \(34\le K<2\cdot10^{19},\ K<n\) with \(n<256K\) when
\(K<2904\) and \(n<64K\) when \(K\ge2904\). Additional terminal
configurations and node-specific estimates cover parts of that
region. At the fourth positive node from the right the
finite-prefix and Hermite certificates cover all permitted heights
through rank \(133\) and from rank \(11\,200\); these node-specific
results require the other nodes for a board-level conclusion.
The unrestricted two-column theorem, the general nested-matroid
conjecture and Alexandersson's interlacing question for successive
rows remain open.

\paragraph{Provenance.}
Chengyi Fang initiated and directed the work. AI systems developed
the proofs, wrote the programs and prepared the manuscript under his
direction. He has not independently verified the proofs. The
\href{https://github.com/F1Justin/MathLab/releases/tag/schubert-jacobi-v1.0.0}{first-edition archive}
contains the original boundary and Chebyshev computations.
The present proof collection is indexed by
\path{research/phase-ten/verification/closeout-schubert.md}.
It identifies the underlying proof files, the original run
receipts, the separate argument reviews, and the remaining
computational obligations. Long interval estimates in this paper
refer to the named companion proofs. The all-rank results combine
these estimates with the mathematical reductions above.

\end{document}